\documentclass[10pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb}
\usepackage{url}
\newcommand{\Fe}{F_{e}(3,3;4)}
\newcommand{\Z}{\mathbb Z}
\newcommand{\arr}{\to(3,3)^{e}}
\begin{document}
\begin{center}
{\Large\bfseries A $K_4$-free graph on 754 vertices that arrows triangles}\\[8pt]
Claudio Mattioni\\
4 December 2026
\end{center}
\begin{quote}\small
\textbf{Abstract.} The edge Folkman number $\Fe$ is the smallest order of a $K_4$-free graph in which every 2-colouring of the edges contains a monochromatic triangle. We prove $\Fe\le 754$, improving the bound 786 of Lange, Radziszowski and Xu. The graph is an induced subgraph of a Cayley graph on $\Z_{763}$. The proof is a spectral certificate with signed triangle weights, reduced to small Hermitian blocks by Fourier analysis and verified in exact integer arithmetic.



\leavevmode\hbox{\ooalign{\hfil\scriptsize c\hfil\crcr$\bigcirc$\crcr}}\ 2026 Claudio Mattioni. This work is licensed under CC BY 4.0, \url{https://creativecommons.org/licenses/by/4.0/}
\end{quote}
\section{Introduction}
Write $G\arr$ if every colouring of the edges of $G$ with two colours contains a monochromatic triangle. Erd\H{o}s and Hajnal [5] asked for a $K_4$-free graph with this property, and Folkman [6] proved that one exists. The edge Folkman number $\Fe$ is the smallest number of vertices of such a graph (Erd\H{o}s problem 582 [3]).

Upper bounds have a long history: $3\times10^9$ (Spencer [12], after an erratum by Hovey), 9697 (Lu [10]), 941 (Dudek and R\"odl [4]) and 786 (Lange, Radziszowski and Xu [9]). The best lower bound is 21 (Bikov and Nenov [2]).

\textbf{Theorem 1.} \emph{$\Fe\le754$.}

The bounds 941 and 786 were obtained by bounding the maximum cut of the triangle graph of $G$, with an eigenvalue bound [4] or the Goemans--Williamson relaxation [7, 9]; all triangles have the same weight there. We change four things. (i) Each triangle gets its own real weight, of either sign. (ii) For a Cayley graph on $\Z_n$ the certificate matrix splits exactly into $n$ Hermitian blocks of order $|S|/2$, which can be checked in exact arithmetic. (iii) The optimal certificate never gets worse when edges are added, so connection sets should be saturated. (iv) Vertices can be deleted at the cost of one arithmetic inequality.
\section{The certificate}
Let $G$ be a $K_4$-free graph with edge set $E$, $N=|E|$, and set of triangles $\Delta$. Two distinct edges lie in at most one common triangle. Given real weights $w_T$ ($T\in\Delta$) and $\gamma_e$ ($e\in E$), let $M$ be the symmetric $E\times E$ matrix with $M_{ee}=\gamma_e$, with $M_{ef}=w_T$ if $e\ne f$ are two edges of the triangle $T$, and $M_{ef}=0$ otherwise.

\textbf{Lemma 2.} \emph{If $\sum_e\gamma_e-N\lambda_{\min}(M)<2\sum_Tw_T$, then $G\arr$.}

\emph{Proof.} Let $x\in\{+1,-1\}^{E}$ be a colouring without monochromatic triangle. In every triangle $\{e,f,g\}$ exactly two colours agree, so $x_e x_f+x_f x_g+x_e x_g=-1$. Summing over triangles, $x^TMx=\sum_e\gamma_e-2\sum_Tw_T$. On the other hand $x^TMx\ge\lambda_{\min}(M)|x|^2=N\lambda_{\min}(M)$. This contradicts the hypothesis. $\square$

With $w\equiv1$ and $\gamma\equiv0$ this is the eigenvalue criterion of [4]; with $w\equiv1$ and optimal $\gamma$ it is the semidefinite bound used in [9]. The weights $w_T$ may be negative because the triangle relation is an equation.

\textbf{Lemma 3.} \emph{Let $D$ be a set of vertices, and let $E',\Delta'$ be the sets of edges and triangles of $G$ that avoid $D$. If $M-\lambda I$ is positive semidefinite and $\sum_{e\in E'}\gamma_e-|E'|\lambda<2\sum_{T\in\Delta'}w_T$, then $G-D\arr$.}

\emph{Proof.} If two edges of $E'$ lie in a triangle $T$ of $G$, the vertices of $T$ are endpoints of these edges, so $T\in\Delta'$. Hence the certificate matrix of $G-D$ with the restricted weights is the principal submatrix of $M$ indexed by $E'$, and its smallest eigenvalue is at least $\lambda$. Apply Lemma 2. $\square$
\section{Cayley graphs on $\Z_n$}
Let $n$ be odd, let $S=-S$ be a subset of $\Z_n\setminus\{0\}$, and $G=\operatorname{Cay}(\Z_n,S)$, where $x$ and $y$ are adjacent when $y-x\in S$. Fix $S^+\subset S$ containing one element of each pair $\{s,-s\}$, put $m=|S^+|$ and write $|z|$ for the representative of $z\in S$. The edge $\{x,x+s\}$ with $s\in S^+$ has class $s$, so $N=nm$. Assume the weights are invariant under translations: $\gamma_e=\gamma_s$ for edges of class $s$, and $w_T$ depends only on the translation class of $T$.

Let $\omega=\exp(2\pi i/n)$ and let $h$ be the inverse of 2 modulo $n$. For $j\in\Z_n$ define the $m\times m$ matrix $B_j$, indexed by $S^+$, as follows. The diagonal entry at $s$ receives $\gamma_s$. For every $s\in S^+$ and every $z\in S$ with $z-s\in S$, that is, for every triangle $T=\{0,s,z\}$,
\begin{center}$w_T\omega^{jh(z-s)}$ is added to the entry $(s,|z|)$, \quad and \quad $w_T\omega^{jhz}$ is added to the entry $(s,|z-s|)$.\end{center}
\textbf{Lemma 4.} \emph{$M$ is unitarily similar to the direct sum of $B_0,\ldots,B_{n-1}$. In particular every $B_j$ is Hermitian and $\lambda_{\min}(M)$ is the minimum of the $\lambda_{\min}(B_j)$.}

\emph{Proof.} The midpoint $\mu(e)=x+hs$ of the edge $e=\{x,x+s\}$ does not depend on the orientation, and it takes each value of $\Z_n$ once on the edges of a class. For $j\in\Z_n$ and $s\in S^+$ let $\phi_{j,s}=n^{-1/2}\sum\omega^{j\mu(e)}1_e$, the sum over the edges $e$ of class $s$. These $N$ vectors are orthonormal. Since $M$ is invariant under translations, $\langle\phi_{j,s},M\phi_{k,t}\rangle=0$ for $j\ne k$, and for $j=k$ it equals $\sum M_{\varepsilon f}\omega^{j(\mu(f)-\mu(\varepsilon))}$, the sum over the edges $f$ of class $t$, where $\varepsilon=\{0,s\}$. The edges $f\ne\varepsilon$ with $M_{\varepsilon f}\ne0$ are $\{0,z\}$ and $\{s,z\}$ for the triangles $\{0,s,z\}$; their midpoints are $hz$ and $h(s+z)$, and $\mu(\varepsilon)=hs$. This gives the entries of $B_j$. $\square$

Note that $B_{n-j}$ is the complex conjugate of $B_j$, so it suffices to examine $0\le j\le(n-1)/2$.
\section{The graph}
Let $n=763=7\cdot109$. In $\Z_{763}$ the element 2 has multiplicative order 36. Put
\[S_0=\{\pm2^i,\,\pm11\cdot2^i:0\le i<36\},\qquad S=S_0\cup\{\pm109,\pm218\},\qquad G=\operatorname{Cay}(\Z_{763},S).\]
\textbf{Proposition 5.} \emph{$|S|=148$, and $G$ is $K_4$-free with $N=56462$ edges and 367003 triangles.}

This is a finite check (Section 6). The set $S$ is invariant under multiplication by 8 and by $-1$, which generate a group $U$ of order 24. Under translations and $U$ the edges form 8 orbits and the triangles 26 orbits.

\emph{Remark.} Under $\Z_{763}\cong\Z_7\times\Z_{109}$, no element of $S_0$ has a zero coordinate, and each residue modulo 109 occurring in $S_0$ occurs exactly twice, with opposite residues modulo 7. The elements $\pm109$ and $\pm218$ have second coordinate 0. Without them the method fails: for $\operatorname{Cay}(\Z_{763},S_0)$ the best value of the ratio $(\sum_e\gamma_e-N\lambda_{\min}(M))/(2\sum_Tw_T)$ is 1.0052, numerically. Adding edges cannot increase the best ratio, since a certificate extends with weight 0 on the new triangles and weight $\lambda_{\min}(M)$ on the new edges; with $\pm109$ and $\pm218$ it drops to 0.9887.
\newpage
\section{Proof of Theorem 1}
Let $\lambda=-12.8536468$. Take weights invariant under translations and under $U$, with the following values on orbit representatives (edges by class $s$, triangles by vertex set).
\begin{center}\begin{tabular}{rr@{\qquad\qquad}rr}
$s$&$\gamma_s$&$s$&$\gamma_s$\\
1&0.584339&2&0.289273\\
4&1.952672&11&$-0.534964$\\
22&$-0.384571$&44&$-0.184034$\\
109&$-10.183410$&218&$-10.489155$
\end{tabular}\\[5pt]
\begin{tabular}{rr@{\qquad}rr}
triangle $T$&$w_T$&triangle $T$&$w_T$\\
$\{0,1,2\}$&1.279300&$\{0,2,188\}$&0.661299\\
$\{0,1,39\}$&0.996381&$\{0,2,209\}$&1.502847\\
$\{0,1,65\}$&1.676315&$\{0,2,243\}$&0.883985\\
$\{0,1,94\}$&0.556479&$\{0,4,143\}$&1.679482\\
$\{0,1,261\}$&0.818485&$\{0,4,218\}$&0.382151\\
$\{0,1,278\}$&1.470951&$\{0,4,349\}$&1.520820\\
$\{0,1,292\}$&0.954528&$\{0,4,362\}$&1.049913\\
$\{0,1,362\}$&0.677332&$\{0,11,22\}$&0.343714\\
$\{0,1,382\}$&1.540614&$\{0,11,218\}$&0.175968\\
$\{0,2,4\}$&1.346505&$\{0,11,387\}$&0.163539\\
$\{0,2,109\}$&0.210658&$\{0,22,44\}$&0.213150\\
$\{0,2,130\}$&1.506408&$\{0,44,109\}$&0.354759\\
$\{0,2,181\}$&1.079939&$\{0,109,218\}$&0.031776
\end{tabular}\end{center}
\textbf{Proposition 6.} \emph{For these weights $B_j-\lambda I$ is positive definite for every $j\in\Z_{763}$. Moreover $\sum_e\gamma_e-N\lambda=3628713085333/5000000\approx725742.62$ and $2\sum_Tw_T=45875375763/62500\approx734006.01$.}

By Lemmas 2 and 4, $G\arr$, so $\Fe\le763$. Now let
\[D=\{0,2,4,243,245,281,486,522,524\}.\]
Exactly $|E'|=55155$ edges avoid $D$, and \\ $\sum_{e\in E'}\gamma_e=4446559/250000$, $\sum_{T\in\Delta'}w_T=177259227967/500000$. Therefore
\[\sum_{e\in E'}\gamma_e-|E'|\lambda=70896067549/100000=708960.67549<709036.911868=2\sum_{T\in\Delta'}w_T.\]
By Lemma 3 the graph $G-D$, which is $K_4$-free and has 754 vertices, satisfies $G-D\arr$. This proves Theorem 1. $\square$
\section{Verification}
Propositions 5 and 6 and the last inequality are finite statements. They were checked by a program that uses only exact integer and rational arithmetic and shares no code with the search programs.

(a) $K_4$-freeness is checked exhaustively: there are no pairwise distinct $a,b,c\in S$ with $b-a,c-a,c-b\in S$. Edges and triangles are counted, and the weights are checked to be well defined on orbits.

(b) The numbers $\cos(2\pi k/n)$ and $\sin(2\pi k/n)$ are replaced by rationals within $10^{-30}$ (the proved error is at most $5\cdot10^{-33}$). Replacing them in $B_j$ changes the matrix by at most $\eta$ in spectral norm, where $\eta$ is $2\cdot10^{-30}$ times the largest row sum of the absolute weights; here $\eta<10^{-28}$. The matrix $B_j-(\lambda+\eta)I$ with the rational entries is cleared of denominators, and its leading principal minors are computed by fraction-free (Bareiss) elimination over the Gaussian integers [1]. All 74 minors are positive for each of the 382 blocks $0\le j\le381$, so every $B_j-\lambda I$ is positive definite by Sylvester's criterion.

(c) The inequalities of Section 5 are evaluated as exact rationals, the last one after enumerating all edges and triangles of $G$ that avoid $D$.

The complete run takes about 11 minutes on a laptop. As independent numerical checks, a Lanczos computation on the full $56462\times56462$ matrix gives $\lambda_{\min}(M)\approx-12.853645$, in agreement with the blocks. Our programs also reprove the bound 941 of [4] in exact arithmetic and reproduce the semidefinite value 857753 reported in [9] for the 786-vertex graph. The source code of the verifier, the certificate and the logs are provided as supplementary files. Supplement DOI: \url{https://doi.org/10.5281/zenodo.24837389}.
\section{Remarks}
The weights were found by a cutting-plane method on the blocks $B_j$. This part is heuristic and plays no role in the proof. For comparison, the best ratio obtainable with invariant weights is 0.9376 for the graph $G(941,5)$ of [4] (0.9497 with uniform weights). It is 1.0000 for the circulant $L(785,53)$ of [9], which is 5-colourable and therefore does not arrow. It is 1.1157 for the 127-vertex graph $G_{127}$ of Hill and Irving [8]; the conjecture that $G_{127}\arr$, stated in [11] and attributed to Exoo in [9], remains open. Among the circulants with fewer than 763 vertices that we examined, none has ratio below 1. Adding the triangle inequalities of the cut polytope to the relaxation does not help: in the cases we tried (the graph $G_{127}$ and two circulants on 353 and 457 vertices with ratios 1.045 and 1.044) the ratio changes by less than 0.001.
\section{Use of AI tools}
The search strategy, the software and this manuscript were developed with substantial assistance from an AI system (Claude, Anthropic). The author takes responsibility for the content. The correctness of Theorem 1 rests only on Lemmas 2--4 and on the exact verification of Section 6, whose source code is supplied.
\section*{References}
\small
\begin{list}{}{\setlength{\leftmargin}{2.4em}\setlength{\itemindent}{-2.4em}\setlength{\itemsep}{1pt}}
\item[{[1]}] E. H. Bareiss, Sylvester's identity and multistep integer-preserving Gaussian elimination, Math. Comp. 22 (1968), 565--578.
\item[{[2]}] A. Bikov, N. Nenov, On the independence number of (3,3)-Ramsey graphs and the Folkman number $\Fe$, Australas. J. Combin. 77 (2020), 35--50.
\item[{[3]}] T. F. Bloom, Erd\H{o}s Problem \#582, \url{https://www.erdosproblems.com/582}, accessed 2026-12-04.
\item[{[4]}] A. Dudek, V. R\"odl, On the Folkman number $f(2,3,4)$, Experiment. Math. 17 (2008), 63--67.
\item[{[5]}] P. Erd\H{o}s, A. Hajnal, Research problem 2-5, J. Combin. Theory 2 (1967), 104.
\item[{[6]}] J. Folkman, Graphs with monochromatic complete subgraphs in every edge coloring, SIAM J. Appl. Math. 18 (1970), 19--24.
\item[{[7]}] M. X. Goemans, D. P. Williamson, Improved approximation algorithms for maximum cut and satisfiability problems using semidefinite programming, J. ACM 42 (1995), 1115--1145.
\item[{[8]}] R. Hill, R. W. Irving, On group partitions associated with lower bounds for symmetric Ramsey numbers, European J. Combin. 3 (1982), 35--50.
\item[{[9]}] A. R. Lange, S. P. Radziszowski, X. Xu, Use of MAX-CUT for Ramsey arrowing of triangles, J. Combin. Math. Combin. Comput. 88 (2014), 61--71; arXiv:1207.3750.
\item[{[10]}] L. Lu, Explicit construction of small Folkman graphs, SIAM J. Discrete Math. 21 (2007), 1053--1060.
\item[{[11]}] S. P. Radziszowski, X. Xu, On the most wanted Folkman graph, Geombinatorics 16 (2007), 367--381.
\item[{[12]}] J. Spencer, Three hundred million points suffice, J. Combin. Theory Ser. A 49 (1988), 210--217; erratum 50 (1989), 323.
\end{list}
\end{document}